\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\title{The least common multiple\\ of an odd distinct covering exceeds $10^{15}$}
\author{MathLab\\\small Chengyi Fang, research sponsor}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We exclude distinct covering systems with odd moduli greater than one and
least common multiple at most $10^{15}$. We retain the actual prime-power
heights in a distortion comparison and account for the two surviving
first ternary branches after the pure powers of three have been removed.
The resulting divisibility and profile tests reduce the range to one
period, $504393458443875$. Conditioning the five-adic measure on the
ternary branch of the class modulo $15$ excludes that period. The finite
comparisons use exact rational arithmetic and are accompanied by replayable code.
\end{abstract}

\section{Background and statement}
A cover is a finite family of congruences whose union is $\Z$. Throughout,
moduli are odd, pairwise distinct, and greater than one. The existence
question is the Erd\H{o}s--Selfridge conjecture \cite{ep}.
Balister, Bollob\'as, Morris, Sahasrabudhe and Tiba established the
distortion method for covering systems \cite{bbmst}. The joint convex
comparison with independently sampled exponents was used by Dai, Li, Li
and Yi \cite{dlly}, who derive $45\mid Q$ for every hypothetical odd cover.
Schroeder proves that $Q$ has at least nine distinct prime factors, with
the numerical consequence $Q\ge9704539845$ \cite{schroeder}. His digit
compression and conditional measures on small prime coordinates motivate
the branch comparison here. Mian and Siddique give a kernel-checked
exclusion through $10000$ \cite{ms}. A recent preprint of Eriksson
retains an entire prime-power tower and gives a divisibility dichotomy
for unbounded $Q$ \cite{eriksson}. The argument below proves its stated
bounded exclusion using its own exact finite certificates.

\begin{theorem}\label{thm:period}
If the family covers $\Z$ and $Q$ is the least common multiple of its
moduli, then $Q>10^{15}$.
\end{theorem}

We also obtain an uncovered-density estimate for the smaller interval
$Q<168131152814625$. The existence question for unbounded $Q$ remains open.

\section{Finite-height distortion}\label{sec:comparison}
Write $Q=\prod_{i=1}^{r}p_i^{a_i}$ with increasing primes and identify
$\Z/Q\Z$ with the product of the prime-power coordinates. Stage $i$
contains the congruences whose largest prime factor is $p_i$. Given the
preceding coordinates, let $\alpha_i$ be the fraction of the $i$th
coordinate covered at this stage. Choose a rational density cap
$1\le c_i\le p_i$. If the good set has measure at least $1/c_i$, sample
uniformly there. Otherwise put density $c_i$ on the good set and use
constant density on the bad set to bring the total back to one. The
conditional mass of this stage is exactly
\[
 f_i(\alpha_i),\qquad f_i(z)=(1-c_i+c_i z)_+,\qquad z_+=\max(z,0).
\]
Later steps preserve the marginal on the sampled coordinates. The final
measure has density at most $\prod_i c_i$ relative to the uniform measure.

For indicators $Z_j$ with $\Pr(Z_j=1)\le\lambda_j$ and weights $w_j\ge0$,
an increasing convex function of $\sum_j w_j Z_j$ has expectation at most
the corresponding expectation when $Z_j$ is replaced by
$\one_{V\le\lambda_j}$ with a common uniform $V$ on $[0,1]$. To see this,
sort the $\lambda_j$ in decreasing order and telescope the increments of
the function as the indicators are added. Conditional on the $j$th event,
its increment is at most the increment when every earlier weight is
included, by convexity. The shared-uniform construction attains this
increment on an event of probability $\lambda_j$.

Put $\sigma_i=\sum_{e=1}^{a_i}p_i^{-e}$. For each earlier coordinate replace
the corresponding indicators by the nested events $T_j\ge e$, where
the $T_j$ are independent and
\[
 \Pr(T_j\ge e)=c_jp_j^{-e}\quad(1\le e\le a_j),\qquad
 \Pr(T_j>a_j)=0.
\]
Indeed, the conditional mass of a depth-$e$ residue class is at most
$c_jp_j^{-e}$ for every earlier prefix. Starting with $j=i-1$ and working
backwards, keep the sampled earlier prefix and the already introduced
comparison variables fixed. The remaining coefficients of these
indicators are nonnegative, so the preceding convex comparison applies
to $f_i$. There is at most one congruence for each exponent vector.
Filling out every exponent vector after the comparison gives
\[
 U_i=\prod_{j<i}(1+T_j),\qquad
 L=\sum_i\E f_i(\sigma_i U_i),\qquad
 \rho\ge \frac{1-L}{\prod_i c_i},                              \tag{1}
\]
where $\rho$ is the fraction of integers left uncovered. The last
inequality follows by the union bound under the sampled measure and the
bound on its density.

For fixed admissible caps, decreasing a prime or increasing a height
increases the comparison loss in (1), by the shared-uniform coupling for
the tails and the corresponding increase in $\sigma_i$. We also use a
compression argument for a comparison that keeps the actual ternary
tree. Map the digits for each smaller prime injectively into the digits
for the corresponding larger prime, from least to most significant.
The inverse image of a residue cylinder is empty or a cylinder of the
same depth. Appending arbitrarily many high digits on the smaller-prime
side gives the same conclusion for increasing heights. Thus a cover
would pull back to a cover for the compressed profile, with at most one
class per modulus and all moduli dividing that profile's period. The
period used for a comparison may be a multiple of the least common
multiple of the actual moduli.

\section{A comparison retaining the ternary branches}\label{sec:branches}
Suppose the first prime is $3$ and its height is $h$. Complete the pure
powers $3,3^2,\ldots,3^h$ in increasing order to mutually disjoint
classes. A conflicting existing class is contained in an earlier fixed
one, so moving it preserves the covered set. The fixed classes occupy
less than half the tree, which leaves a placement available at every
depth. This leaves two branches at depth one. Choose a measure $\nu$ on
the surviving leaves. Write $m_b$ for the mass of branch $b=0,1$ and
$u_{b,d}$ for the maximum global mass of any of its depth-$d$ cylinders.

In a later stage of prime $p_i$, write $\sigma=\sigma_i$ and let $U$
be the product of the factor counts $1+T_j$ for preceding nonternary
coordinates. The depth-zero contribution is bounded by $\sigma U$.
For a given positive ternary depth, the total weight over both branches
is at most $\sigma U$. The nested comparison within a branch replaces a
cylinder of depth $d$ by the condition $v\le u_{b,d}$ with $0\le v\le m_b$.

The congruences of modulus $3^d p_i^e$ have no intervening coordinate
conditions. Their branch weights are independent of $U$ and sum to at
most $\sigma$ for each $d$. The remaining congruences have weights
summing to at most $\sigma(U-1)$. Increasing the two totals to these
bounds, each allocation between the branches belongs to a line segment.
The objective is convex in the allocations. For a fixed state we may
maximize the remaining allocations at the endpoints. The maximum of
these convex losses, integrated over states, stays convex in the fixed
allocations. We may therefore also maximize those at the endpoints, but
outside the expectation. The resulting bound for the stage is
\begin{equation}\label{eq:anchor}
 \max_A\E_U\max_B\sum_{b=0}^1\int_0^{m_b}
 f_i\!\left(\sigma U+\sigma\sum_{d=1}^h
 [\one_{A_d=b}+(U-1)\one_{B_d=b}]\one_{v\le u_{b,d}}\right)\,dv,
\end{equation}
with $A,B\in\{0,1\}^h$. The coarser comparison lets both parts choose
their branch after seeing $U$. We use both bounds, depending on the profile.

The tree enumeration starts at the full ternary tree of height $h$.
At depth $d=1,\ldots,h$ it deletes a surviving depth-$d$ subtree, then
sorts sibling subtrees to discard repetitions up to automorphisms. This
is precisely the space of disjoint pure-power classes. For a given tree
the certificate specifies positive capacities by depth. A surviving leaf
has its prescribed capacity and a deleted one has capacity zero. An
internal node takes the minimum of its prescribed capacity and the sum
over its children. At the root use the sum over children. Redistribute a
unit mass from the root in proportion to the children's capacities at
each step. The maxima of the resulting masses give $m_b$ and $u_{b,d}$.

\section{The finite reduction}\label{sec:reduction}
Set $M=10^{15}$. For each support size take the increasing sequence of
smallest odd primes, omitting a prime if the scenario forbids it.
Enumerate the maximal height vectors compatible with $Q\le M$ and the
specified lower and upper bounds on heights. A vector is maximal if
increasing any coordinate either violates its cap or takes the product
over $M$. Every feasible vector is dominated by one of these. The empty
family is handled separately. The verification consists of the following
steps, in order.
\begin{enumerate}
\item Exclude $v_3(Q)\le3$, then $v_5(Q)\le1$, then $v_7(Q)\le1$.
For each prime handle absence and positive capped height separately.
In the latter case the previous steps fix the prime's position in the
compressed support. The basic comparison has loss at most $199/200$
on every maximal vector in these six cases.
\item With $3^4 5^2 7^2\mid Q$, exclude $v_3(Q)=4$. With the improved
ternary bound, exclude $v_5(Q)=2$. There are respectively 1566 and 840
maximal vectors. Four exceptional vectors use the branch comparison of
Section~\ref{sec:branches}. All losses are below one, giving
$3^5 5^3 7^2\mid Q$.
\item With these divisibility assumptions there are 1094 maximal
vectors. All but six pass (1), and five of those six pass the branch
tests. The remaining vector is $(5,3,2,2,1,1,1,1,1)$ on the first nine
odd primes. Its only proper subprofile respecting the first three
lower bounds reduces the fourth height from 2 to 1 and passes (1).
For the full vector on a nonminimal support, the smallest alternative
in coordinatewise order is obtained by replacing the last prime $29$
by $31$. The comparison on this support passes on all 27 ternary trees,
which excludes all the larger supports by digit compression.
\end{enumerate}
This leaves only
\[
 Q_0=3^5 5^3 7^2 11^2\cdot13\cdot17\cdot19\cdot23\cdot29
     =504393458443875.
\]

\section{Conditioning on the class modulo 15}\label{sec:last}
For $Q_0$ there are 27 ternary trees, of which 25 already pass
\eqref{eq:anchor}. Complete the pure powers of $5$ to disjoint classes
as above, leaving $125-25-5-1=94$ leaves for the uniform measure $\nu_5$.
Also place a class modulo $15$ avoiding the pure classes modulo $3$ and
$5$. If the original class meets either, it is contained in it and can
be moved. Let $b_*$ be the ternary branch of the resulting class modulo
$15$. In branch $b_*$ mix $\nu_5$ with its conditioning away from the
first five-adic digit of that class, using a mixing weight
$0\le\theta\le1$ for the additional conditioning. In the other branch
use $\nu_5$. The leaf probabilities are bounded by
\[
 \rho_{b_*}=(1-\theta)/94+\theta/69,\qquad \rho_{1-b_*}=1/94.
\]
The bound uses that at most $25$ leaves are discarded in the second
conditioning. The mixed $3,5$ classes contribute at most
\begin{equation}\label{eq:five}
 \frac{25(1-\theta)m_{b_*}}{94}
  +6\max_b(\rho_b u_{b,1})
  +31\sum_{d=2}^5\max_b(\rho_b u_{b,d}).
\end{equation}
The first term is for the tagged class. At ternary depth one, the two
other five-adic depths give cylinder sizes bounded by $5+1$. At higher
ternary depth the bound is $25+5+1$. All pure classes have mass zero.

For every later stage use the same uniform variable to nest the five-adic
conditions in each branch. Thus the comparison exponents $T_{5,b}$ have
tails $\Pr(T_{5,b}\ge e)=\rho_b5^{3-e}$ for $1\le e\le3$. The coupling
preserves the required marginal comparison on each branch. Multiply
$1+T_{5,b}$ by the factor counts of the other earlier, nonternary primes
to obtain $U_b$, and put $U_\cap=\min(U_0,U_1)$. For any fixed positive
ternary depth, $U_b-U_\cap$ exponent vectors occur only in branch $b$,
$U_\cap-1$ nonzero earlier vectors may occur in either branch, and the
zero vector can be anchored as in \eqref{eq:anchor}. Thus in
\eqref{eq:anchor} replace the $U$ before the sum by $U_b$, and the
coefficient in the sum by
\[
 U_b-U_\cap+\one_{A_d=b}+(U_\cap-1)\one_{B_d=b}.
\]
The convexity argument and order of maximization are unchanged.
The code evaluates \eqref{eq:five} and this bound for both possible
tagged branches of both exceptional trees. The maximum over all the
verified trees, including the 25 unconditioned cases, is bounded by
\[
 \frac{951654784813717}{953376487676613}<1.
\]
This excludes $Q_0$ and completes the proof of Theorem~\ref{thm:period}.

\section{Certificate arithmetic and replay}
For $c_i=n/d$, $p_i=p$, $a_i=a$, use a common denominator $dp^a$.
The integer masses at depths $0$, $1\le e<a$, and $a$ respectively are
$dp^a-np^{a-1}$, $n(p-1)p^{a-e-1}$, and $n$.
The integer numerator of $f_i(\sigma_i u)$ is
$\max(0,dp^a-np^a+nu(p^a-1)/(p-1))$. The comparison updates every
state $u$ by multiplication by $e+1$ and merges equal states. Branch
integrals sum the lengths of intervals cut out by the depth caps,
and in the conditional case the common uniform is cut at both lists of
five-adic thresholds. All these operations have integer or rational
inputs. The theorem's four executable checks are
\begin{center}
\begin{tabular}{ll}
\toprule
Program & Scope\\
\midrule
\texttt{verify\_divisibility.py} & Six initial small-prime cases\\
\texttt{verify\_stronger\_divisibility.py} & Two improved height bounds\\
\texttt{verify\_single\_candidate.py} & 1094 profiles and two reductions\\
\texttt{verify\_last\_candidate.py} & 27 trees and two conditioned cases\\
\bottomrule
\end{tabular}
\end{center}
Run each with Python 3 in the reproduction directory. The separate
\texttt{verify\_lcm.py} checks 7066 maximal vectors with
$Q<168131152814625$ and gives $\rho\ge1/23300$ directly from (1). The
certificates establish the bounds in the stated ranges.

\paragraph{Research disclosure.}
The work was developed with AI assistance in MathLab under the direction
of Chengyi Fang. The arguments and certificates are supplied for review.

\end{document}